\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[final]{microtype}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.85in,centering,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,57,87}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Uniform linearity of graph manifold groups},pdfauthor={},
 pdfsubject={Faithful representations of graph manifold groups}}
\usepackage[capitalize,noabbrev]{cleveref}
\newtheorem{mainthm}{Theorem}

\crefname{mainthm}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\Hp}{H^1_{\mathrm{par}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cT}{\mathcal T}

\newcommand{\cL}{\mathcal L}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\title[Uniform linearity of graph manifold groups]{Uniform linearity of graph manifold groups}
\date{}
\begin{document}
\begin{abstract}
The fundamental group of every compact orientable irreducible graph
manifold with empty or toroidal boundary embeds in the real general
linear group of degree \(1372\). We prescribe peripheral translations
on Seifert pieces by a relative cup product and match the resulting
representations using all characters of the boundary lattice modulo
seven. Over a field of characteristic zero and positive transcendence
degree, a uniform bound exists exactly when adjoining all roots of
unity gives a finite extension. The obstruction already occurs in
nonpositively curved integral homology spheres with one JSJ torus.
For these examples, a random walk on joint eigenspaces gives exponential
lower bounds in triangulation complexity for the least faithful unitary
dimension, the least faithful dimension in every positive characteristic,
and the minimum degree of a fibered cover.
\end{abstract}
\maketitle
\markboth{Uniform linearity of graph manifold groups}{Uniform linearity of graph manifold groups}

\section{Introduction}

How large a matrix group is needed to contain the fundamental group of a
three-manifold? The question has two distinct aspects. A representation of
a finite-index subgroup can always be induced to the whole group, but its
dimension is then multiplied by the index. In a graph manifold, even one
Seifert piece can have exceptional fibers of arbitrarily large order. The
standard passage to a product of a surface and a circle can therefore lose
all control of the dimension.

For a field \(K\) write \(m_K(G)\) for the least \(d\) such that
\(G\) embeds in \(\GL_d(K)\), with value infinity if there is no such \(d\).
We use graph manifold to mean a compact connected orientable irreducible
three-manifold with empty or toroidal boundary which splits along
incompressible tori into Seifert fiber spaces. We allow the splitting to
be empty. All representations here are of abstract groups.

\begin{mainthm}\label{main}
For every graph manifold \(M\),
\[
                    m_{\R}(\pi_1 M)\le 1372 .
\]
The bound is \(686\) if \(M\) is obtained by gluing Seifert pieces with
orientable base orbifolds of negative Euler characteristic and nonempty
boundary, with distinct fiber slopes at every gluing torus.
\end{mainthm}

The smaller bound allows self-gluings, arbitrary nonzero fiber intersection
numbers and unpaired boundary tori. In the general case a single character
with values in \(\Z/2\) suffices to reduce the nongeometric case to this
setting. In particular, the bound concerns the original group.

The linearity question and the uniform dimension question form the two
parts of Problem~3.37 in the Kirby list \(K3\) \cite{Kthree}. Button \cite[Theorem~5.4 in the revised manuscript]{Button}
exhibited a closed graph manifold group with no faithful
four-dimensional representation over any field.
Aschenbrenner, Friedl and Wilton \cite[Question~7.3.1(2)]{AFW}
ask for a uniform real bound and point out the difficulty already for
Seifert fiber spaces. Wise
\cite[Theorem~1 and Section~5]{Wise} constructs five-dimensional
representations on a finite cover in the closed nongeometric case.
The pieces of the cover are products of the circle with orientable
surfaces of positive genus having a positive even number of boundary
circles, with distinct fiber slopes across the cutting tori. Wu and Ye
\cite[Theorem~0.1]{WY} obtain a bound of \(73\) on a finite cover of
a closed nongeometric graph manifold. These results settle the remaining
linearity case for compact three-manifolds. The index issue for dimension
bounds is noted explicitly in \cite[Remark~0.3]{WY}. \Cref{main}
answers the uniform dimension question for graph manifolds. It leaves
open the general case of decompositions with hyperbolic pieces.

The behavior changes when one rules out unipotent elements of infinite
order. Put \(m_{\rm u}(G)=\min\{d:G\hookrightarrow {\rm U}(d)\}\)
and let \(m^{(\ell)}(G)\) be the least dimension over all fields of prime
characteristic \(\ell\), using the same convention for empty minima.

Write \(v(M)\) for the least degree of a connected finite cover
of \(M\) fibering over the circle with connected fiber, again allowing infinity.

\begin{mainthm}\label{separation}
For every coprime pair \(a,b\ge2\) there is a closed nonpositively
curved graph manifold \(M=M(a,b)\) which is an integral homology
sphere with one JSJ torus. Set \(G=\pi_1 M\) and \(n=ab\). Then
\(m_{\R}(G)\le686\), whereas
\[
  \min\{m_{\rm u}(G),\,m^{(\ell)}(G),\,v(M)\}
        \ \ge\ \frac{\pi}{\arcsin(1/n)}>3n
              \qquad\text{for every prime }\ell .
\]
All three quantities are finite. In every representation of dimension
less than \(\pi/\arcsin(1/n)\) over any field, both regular
fibers have only roots of unity as eigenvalues.
\end{mainthm}

We glue two copies of the same torus knot exterior by a meridional
twist, with opposite orientations on the two copies. For comparison,
Ni and Zhang \cite[Lemma~5.1]{NZ} studied representations into
\(\SL_2(\C)\) for gluings interchanging meridians and regular fibers.
We use the joint eigenspace method of Douba \cite{DoubaCurves}, who
found virtually unipotent elements in certain graph manifolds that
admit no metric of nonpositive curvature. Here the issue is quantitative.
The joint multiplicities define a bipartite multigraph. A nontorsion
eigenvalue would force a random walk eigenvalue so close to one that
the multigraph must have many edges. Each edge costs one dimension.
Thus when \(3n>686\), any faithful representation realizing our real
bound contains nontrivial unipotents, even though the group embeds
in a unitary group.

The same examples detect a constraint on the coefficient field.
Let \(\mu_\infty\) denote the roots of unity in an algebraic closure.

\begin{mainthm}\label{fields}
Let \(K\) have characteristic zero and positive transcendence degree
over \(\Q\). The following are equivalent:
\begin{enumerate}
\item The numbers \(m_K(\pi_1 M)\) are bounded over all graph manifolds.
\item They are bounded over the homology spheres \(M(a,b)\) of
\cref{separation}.
\item \(e=[K(\mu_\infty):K]\) is finite.
\end{enumerate}
When these hold, \(1372e\) is a uniform bound in the first assertion.
The implication from the second to the third holds for every
characteristic-zero field.
\end{mainthm}

More precisely, a single indeterminate over the cyclotomic field
suffices for all the constructions. In the opposite direction,
\cref{exponential} gives a sequence of the homology spheres for which
the three lower bounds in \cref{separation} and the least faithful
dimension over each fixed finitely generated field of characteristic
zero admit exponential lower bounds in the number of tetrahedra.
In particular, this gives a limitation on quantitative virtual
fibering for nonpositively curved three-manifolds, a question recorded
by Futer \cite[p.~493]{Futer} in the context of work with Bering.

\subsection*{The peripheral problem}
Write \(z\) for a regular fiber and \(c\) for a lift of a base boundary
circle. If the other fiber is \(c^p z^q\), the two additive coordinates
one wants on the boundary are
\[
       c^s z^t\longmapsto s/p,\qquad c^s z^t\longmapsto t-qs/p .
\]
Here \(p\ne0\), and the first coordinate comes from a cusp of a
Fuchsian group. Producing the second
requires independent control of the translation attached to each boundary.
Already on a disk with two cone points there is a difficulty. If
\(x^\alpha=z^a,\ y^\beta=z^{a'},\ xyc=z^h\) and both \(c,z\) act by
central translations in the same one-parameter group, then \(xy\) is
central in the image. Consequently \(x\) and \(y\) commute there, so
\((xy)^{\alpha\beta}=z^{a\beta+a'\alpha}\).
This forces the translation of \(c\) once that of \(z\) is fixed.

We overcome this restriction by prescribing the translation on a
two-dimensional summand \emph{at the boundary}. The complementary
summand has nontrivial monodromy. A relative cup product controls the
error in the product relation when the boundary summands are split
individually. The following sharp version concerns a wholly unipotent
peripheral restriction. Put \(N=e_+e_-^*\) on
\(\R e_+\oplus V\oplus\R e_-\) and \(T(r)=I+rN\).

\begin{mainthm}\label{sharp}
Let \(G\) be the group of an oriented Seifert piece with orientable
base of negative orbifold Euler characteristic and nonempty boundary.
Fix an oriented fiber \(z\) and boundary lifts \(c_i\). Given any
\(r_i\in\R\), there is a faithful representation in \(\SL_8(\R)\)
with \(z\mapsto T(1)\) such that, in a basis for each boundary
preserving \(N\),
\[
            c_i\longmapsto \diag(1,J_6(1),1)\,T(r_i),
\]
where \(J_d(1)\) is a unipotent Jordan block of size \(d\).
For the disk with cone orders \(2,3\), arbitrary prescription is
impossible in any dimension if the middle block is unipotent and
all its Jordan blocks have size at most five.
\end{mainthm}

Thus eight is the least uniform dimension for this marked peripheral
problem. The long block in \cref{sharp} presents a problem for gluing. We show
in \cref{sec:sharp} that at equality the fixed rows and columns needed for
the usual rank-one argument can pair to zero for \emph{every} vertex
element. This is one reason to allow a finite semisimple part.

\subsection*{How the uniform bound is obtained}
For the proof of \cref{main} we allow seventh roots of unity on each
boundary. The number seven enters twice. The smallest hyperbolic disk with two
cones has orders two and three. The inequality
\(\pi/2+\pi/3+\pi/7<\pi\) makes the real two-dimensional companion
construction work even for this disk. At a
different step the three nonzero residues \(1,2,4\) sum to zero modulo
seven, allowing a three-dimensional coefficient system with no fixed
vector at a distinguished boundary. The resulting translation
representation has dimension five over \(\C\).

Finite parts create a new problem. Two fiber slopes can span a proper
sublattice, even one of index divisible by seven. We construct a real
representation of dimension \(49\) of \emph{each piece} whose restriction
on every boundary lattice \(E\) is the regular representation of \(E/7E\).
Tensoring with it gives the same unipotent module on every character
space. The main algebraic point is to construct this representation
when an exceptional multiplicity is divisible by seven. A rank-two
interpolation argument accommodates a repeated eigenvalue forced by
the determinant.

We give the combination criterion first, following the polynomial
shear of Wise \cite{Wise}. Sections~\ref{sec:cup}--\ref{sec:assemble}
construct its input and prove \cref{main}. Section~\ref{sec:sharp} proves \cref{sharp} independently of the
interpolation argument. Sections~\ref{sec:separation} and \ref{sec:field}
prove \cref{separation,fields} and relate the bounds to triangulations.

\section{A peripheral criterion for a graph of groups}\label{sec:criterion}

Consider a finite connected graph of countable groups with at least one edge and edge groups
\(E\simeq\Z^2\). At the two ends of an edge choose independent elements
\(z_v,z_w\in E\), and write \(\lambda_v,\lambda_w:E\to\R\) for the
restrictions of the dual basis of \((E\otimes\R)^*\). Subscripts
distinguish the two ends also for a loop. Put
\[
 J(\lambda)(h)=I+\lambda(h)\mat{0}{1}{0}{0},\qquad
 \cT_E=\Hom(E/7E,\C^\times).
\]
We regard a representation at a vertex as an \(E\)-module by means of
the relevant edge inclusion. The word \emph{end} will always include
this inclusion. Write \(P_i\) for its image at an end \(i\).

\begin{proposition}\label[proposition]{combine}
Suppose the vertex groups have faithful real representations \(\rho_v\)
of the same dimension. At every edge suppose that their complexified
restrictions at both ends are isomorphic to
\begin{equation}\label{standard}
 \bigoplus_{\theta\in\cT_E}\theta\otimes
 \left(J(\lambda_v)^{\oplus2}\oplus
       J(\lambda_w)^{\oplus2}\oplus\one^{\oplus6}\right).
\end{equation}
Use real bases for the trivial-character summand. At the end at \(v\)
call the \(\lambda_w\)-chains geometric and the \(\lambda_v\)-chains
auxiliary. In each pair of chains write \(u_1,u_2\) for the first vectors
and \(l_1,l_2\) for the covectors reading the last coordinates, extended
by zero on all other summands.

Suppose at each vertex and for all ends \(i,j\) there, the matrix
\[
    \big(l_{i,\alpha}\rho_v(g)u_{j,\beta}\big)_{\alpha,\beta=1,2}
\]
for the geometric pair is nonzero whenever \(i\ne j\) or
\(g\notin P_i\). Suppose all such pairings involving an auxiliary row
or column vanish identically. Then the fundamental group of the graph
of groups embeds in \(\GL_{686}(\R)\).
\end{proposition}

\begin{proof}
The dimension in \eqref{standard} is \(49\cdot14\).
For an oriented edge \(e\) from \(v\) to \(w\), choose an intertwiner
\(C_e\) from the space at \(w\) to the space at \(v\). On the trivial
character match the two pairs of chains in order, interchanging geometric
and auxiliary roles. The other characters occur in conjugate pairs.
Use an arbitrary intertwiner on one member and its conjugate on the other.
This gives a real map. Put \(C_{\bar e}=C_e^{-1}\).
These intertwiners are defined on the full edge group, including when the
sublattice generated by \(z_v,z_w\) has index divisible by seven.

Choose a real number \(t\) transcendental over the countable field of all
matrix and basis entries used so far. For each pair take the column
\(u_1+t u_2\) and the row \(l_1+t^2 l_2\). At end \(i\) let \(x_i,\phi_i\)
be the respective sums over the two pairs. Both are fixed by the edge
group and \(\phi_i x_i=0\). If \(i,j\) are opposite ends of \(e\), then
\(C_e x_j=x_i\) and \(\phi_i C_e=\phi_j\). At a vertex the scalar
\(\phi_i\rho_v(g)x_j\) is
\[
                   m_{11}+t m_{12}+t^2m_{21}+t^3m_{22},
\]
where \(m\) is the geometric pairing matrix. It is nonzero for every
transition allowed in a reduced path. Using different exponents for the
row and column keeps the two off-diagonal entries separate even at the
same end.

Choose signs \(\epsilon_{\bar e}=-\epsilon_e\in\{1,-1\}\). For a new
indeterminate \(s\), use the edge maps
\[
                    X_e=(I+\epsilon_e s x_i\phi_i)C_e .
\]
They still intertwine the edge actions and \(X_{\bar e}=X_e^{-1}\).
Thus they define the transport maps of the path groupoid with the
convention that the matrix of a path takes the terminal space to the
initial one. Restrict to loops at a vertex. By the normal form theorem
for graphs of groups \cite[I.5.2, Theorem~11 and Corollary~3]{Serre}, it suffices to consider reduced
paths. In a product
\[
       \rho(g_0)X_{e_1}\rho(g_1)\cdots X_{e_k}\rho(g_k),\qquad k>0,
\]
the coefficient of \(s^k\) is a product of rank-one maps with exactly
\(k-1\) intervening scalar pairings. They are all nonzero by reducedness.
The outside factors are invertible, so the coefficient is nonzero. For
\(k=0\) use vertex faithfulness. Specializing \(s\) to a real number
transcendental over the coefficient field enlarged by \(t\) proves the
claim.
\end{proof}

\section{Prescribing the translation of a boundary lift}\label{sec:cup}

We use the following convention for a Seifert group over an orientable
base of genus \(g\) with \(m\) cone points and \(b\) boundary circles.
The oriented fiber \(z\) is central and the other relations are
\begin{equation}\label{presentation}
 x_j^{\alpha_j}=z^{a_j},\qquad
 \prod_{\nu=1}^g[A_\nu,B_\nu]\prod_{j=1}^m x_j
                   \prod_{i=1}^b c_i=z^h ,
\end{equation}
where \(\alpha_j\ge2\), \(\gcd(a_j,\alpha_j)=1\), and \(c_i\) lifts
the oriented boundary circle. Write \(\Gamma=G/\langle z\rangle\).
With boundary, each peripheral group has integral basis \(c_i,z\).
Unless otherwise indicated \(b>0\) and the orbifold Euler characteristic
is negative.

\subsection{Relative classes}
Remove an open disk about each cone point from the underlying surface.
The resulting surface \(S\) has \(n=m+b\) boundary circles with generators
\((p_1,\ldots,p_n)=(x_1,\ldots,x_m,c_1,\ldots,c_b)\) in this order.
Write \(\Pi=\pi_1 S\). For a finite-dimensional \(\Gamma\)-module \(V\)
over a field of characteristic zero with action \(B\), pulled back to
\(\Pi\), put
\[
 \Hp(V)=\ker\big(H^1(S;V)\longrightarrow H^1(\partial S;V)\big).
\]
We use linear duals over the coefficient field. The spaces \(S\) and
its boundary circles are aspherical. Choosing paths to the boundary
components identifies the restriction maps with those for the
corresponding group homomorphisms. A cocycle in this kernel
restricts to \(a_p=(B_p-I)v_j\) on the \(j\)-th cyclic subgroup. It
therefore vanishes on \(x_j^{\alpha_j}\) and descends to \(\Gamma\).
Conversely every cocycle on \(\Gamma\) satisfies the cone conditions by
averaging over the finite cyclic groups.

Let \(i(V)=\dim V^\Pi\) and \(f_j(V)=\dim\ker(B_{p_j}-I)\). The exact
sequence of the pair and Poincar\'e--Lefschetz duality give
\begin{equation}\label{dimension}
 \dim\Hp(V)=(2g-2+n)\dim V-\sum_{j=1}^n f_j(V)+i(V)+i(V^*).
\end{equation}
Indeed, \(H^2(S;V)=0\), the dimension of the first cohomology of a
circle is its fixed-space dimension, and the cokernel of restriction is
\(H^2(S,\partial S;V)=H^0(S;V^*)^*\). We will also use the perfect
pairing of \(H^1(S,\partial S;V^*)\) with \(H^1(S;V)\). By naturality, the transpose of the forgetful map for \(V^*\)
is, up to sign, the forgetful map for \(V\). Thus its kernel is the
annihilator of \(\Hp(V)\), and the induced pairing between
\(\Hp(V^*)\) and \(\Hp(V)\) is perfect. This uses no semisimplicity.
For the real case with an invariant nondegenerate symmetric form, see
\cite[Section~3]{GHJW}. One can apply that construction to
\(V\oplus V^*\) with the symmetric form given by evaluation in the
two cross terms.

For comparison, Stover and Toledo \cite[Theorem~2.16 in the preprint]{ST}
consider the central extension associated to a complex line bundle
on a closed aspherical manifold. The central \(\Z\) injects into
a quotient of nilpotency class at most two precisely when the rational
first Chern class lies in the image of the ordinary cup product
\(\bigwedge^2 H^1\to H^2\).
Here the pairing has local coefficients, and the relative class
keeps track of the prescribed splittings at the boundary.

\begin{lemma}[Translation lemma]\label[lemma]{translate}
Suppose \(\Hp(V)\ne0\). For arbitrary scalars \(k,r_1,\ldots,r_b\)
there is a representation on \(\langle e_+\rangle\oplus V\oplus
\langle e_-\rangle\) by upper block triangular matrices with diagonal
\(1,B,1\), sending \(z\) to \(T(k)\). For each \(i\) a separate block unitriangular
change of basis gives, simultaneously for all \(s,t\in\Z\),
\begin{equation}\label{normal}
       c_i^s z^t\longmapsto
            \diag(1,B_{c_i}^s,1)\,T(sr_i+tk).
\end{equation}
If \(\Hp(V)=0\), any representation of this form satisfies
\begin{equation}\label{forced}
                \sum_i r_i=k\left(h-\sum_j a_j/\alpha_j\right).
\end{equation}
\end{lemma}

\begin{proof}
Choose a column cocycle \(a\) representing a nonzero parabolic class and
a relative dual class pairing nontrivially with it. Write the latter as
a row cocycle \(b'\) with primitives \(\beta_j\) on the boundary. Our
left action on rows is \(\beta\mapsto\beta B_g^{-1}\). Thus on the
\(j\)-th cyclic subgroup
\[
 a_p=(B_p-I)v_j,\qquad b'_p=\beta_j B_p^{-1}-\beta_j .
\]
The cup cochain is \(\omega(g,h')=b'_g B_g a_{h'}\). Use relative
cochains with differential
\(d(f,l)=(\delta f,\operatorname{res}f-\delta l)\).
The relative cup product is represented by
\((\omega,(\beta_j a|_j)_j)\), as one can also see from
\(\delta(\beta_j a)(p,q)=\beta_j(I-B_p)a_q\).

Since \(\Pi\) is free, there is a scalar cochain \(w\) with
\(\delta w=-\omega\). The matrices
\[
 L_g=\begin{pmatrix}1&b'_g B_g&w_g\\0&B_g&a_g\\0&0&1\end{pmatrix},
 \qquad
 K_j=\begin{pmatrix}1&\beta_j&0\\0&I&v_j\\0&0&1\end{pmatrix}
\]
satisfy \(L_gL_{h'}=L_{gh'}\) and
\[
           K_jL_pK_j^{-1}=\diag(1,B_p,1)T(t_j(p)),
              \qquad t_j(p)=w_p+\beta_j a_p .
\]
Adding \(d(w,0)\) to the relative cup cochain gives
\((0,(t_j)_j)\). Consequently \(\Delta=\sum_j t_j(p_j)\ne0\).
Indeed the image of \(H^1(S)\) on the oriented boundary circles consists
of the tuples of sum zero. This is the point at which the relative
class, including its boundary primitives, is essential.

Set \(u_j=ka_j/\alpha_j\) for a cone and \(u_{m+i}=r_i\).
Multiply \(b',\beta_j,w\) by the common scalar
\(\lambda=(\sum_j u_j-kh)/\Delta\), leaving \(a,B,v_j\) fixed.
Denote the new matrices by \(L^{(\lambda)},K_j^{(\lambda)}\).
Use \(L^{(\lambda)}\) on the handles and assign
\[
            p_j\longmapsto L^{(\lambda)}_{p_j}
                           T(u_j-\lambda t_j(p_j)).
\]
All the added translations are central. At a cone the local splitting gives the matrix
\(\diag(1,B_{x_j},1)T(u_j)\), whose \(\alpha_j\)-th power is
\(T(ka_j)\). The product in \eqref{presentation} is
\(T(\sum_j u_j-\lambda\Delta)=T(kh)\), which proves existence.

Conversely the middle-to-last column of any such representation gives
a cocycle on the base. Its class is parabolic by the prescribed splitting.
If the class vanishes, one global unitriangular conjugation kills the
column. The upper right entry is now additive. On a boundary circle it is
the prescribed translation, by the formula \(t_j=w+\beta_j a\) with
\(a=0\). Applying this character to \eqref{presentation} proves
\eqref{forced}.
\end{proof}

\subsection{A finite part of order seven}
Let \(\zeta=\exp(2\pi i/7)\). The following small coefficient system
is used only to supply translations. We will obtain faithfulness on
the base from a different summand.

\begin{lemma}\label[lemma]{five}
For every piece as above there is a complex representation
\(B:\Gamma\to\SL_3(\C)\) with \(B_{c_i}^7=I\) for every \(i\) and
\(\Hp(B)\ne0\). In particular \cref{translate} supplies a
five-dimensional representation \(P(k,\mathbf r)\) with these middle
blocks.
\end{lemma}

\begin{proof}
For \(g>0\) take the trivial three-dimensional module. Assume \(g=0\).
Regard the allowed order of an original boundary circle as seven and
distinguish one such circle. We may put the circles in any convenient
order by changing the arcs to the basepoint. Interchanging consecutive
circles replaces \((x,y)\) by \((y,y^{-1}xy)\), preserving the product
and the marked conjugacy classes.

We will use a rank-one interpolation. If \(D=\diag(d_1,\ldots,d_l)\)
has distinct nonzero entries, \(s\ne0\), and \({\bf e}\) is the column
of ones, then
\begin{equation}\label{rankone}
 \det(tI-(sI+{\bf e}v^t)D)=
 \prod_i(t-sd_i)-\sum_i v_i d_i\prod_{j\ne i}(t-sd_j).
\end{equation}
Evaluation at \(sd_i\) realizes every monic polynomial of degree \(l\).

Choose two further circles of which at least one has allowed order
\(l\ge3\), if possible. When one order is odd, use that order for
\(l\). All unused circles act trivially. If the other order is even, take \(Y=\diag(1,\eta,\eta^{-1})\) for a primitive
\(l\)-th root \(\eta\), and \(X=-I+{\bf e}v^t\). Use \eqref{rankone}
to give \(XY\) eigenvalues \(\zeta,\zeta^2,\zeta^4\).
Then \(\det X=1\), so \(v^t{\bf e}=2\) and \(X^2=I\). Assign \(X,Y\)
to the chosen circles and \((XY)^{-1}\) to the distinguished one.
Their fixed dimensions are \(1,1,0\), giving \(\dim\Hp(B)\ge1\).

If both orders are odd, use \(Y=\diag(\eta,\eta^{-1})\) and
\(X=\xi I+{\bf e}v^t\) in dimension two, where \(\xi\) is a primitive
root of the other order. Prescribe the eigenvalues \(\zeta,\zeta^{-1}\)
of \(XY\). Then \(X\) has distinct eigenvalues \(\xi,\xi^{-1}\).
All three fixed spaces vanish. Add a trivial line to this module.

The only remaining case is one boundary and at least three cones, all
of order two. Use the first construction with \(l=3\), expressing \(Y\)
as \(J(JY)\), where \(J\) negates the first coordinate and exchanges
the other two. Both factors are involutions of fixed dimension one.
For these four circles \eqref{dimension} gives a lower bound \(6-3=3\).
Each additional identity circle contributes zero net change to the
dimension formula.
\end{proof}

\section{A full set of peripheral characters}\label{sec:regular}

The purpose of this section is to produce a representation \(Q\) of \(G\)
whose restriction to every peripheral group \(E\) is \(\R[E/7E]\).
We also need control of the subspace on which the fiber acts trivially.
We make that choice first.

\subsection{A real companion to the holonomy}
Let \(j:\Gamma\to\PSL_2(\R)\) be the holonomy of the complete
finite-area hyperbolic orbifold obtained by replacing the boundary
circles by cusps. Its pullback to the free group \(\Pi\) lifts to
\(F:\Pi\to\SL_2(\R)\). Choose signs on the free generators so that
each cone generator has trace \(2\cos(\pi/\alpha_j)\) and all but the
last cusp have trace two. Write \(2\epsilon_i=\tr F_{c_i}\).

\begin{lemma}\label[lemma]{companion}
There is a representation \(D:\Pi\to\SL_2(\R)\) for which
\[
 \tr D_{x_j}=\tr F_{x_j},\qquad
 \operatorname{spec}D_{c_i}=\{\epsilon_i\zeta^{a_i'},
                                \epsilon_i\zeta^{-a_i'}\},
 \qquad a_i'\in\{1,3\}.
\]
Consequently \(U=F\otimes D\) and \(Q_0=\Sym^6 D\) descend to real
representations of \(\Gamma\). The representation \(U\) is projectively faithful.
At a cusp the complexification of \(U\) has two blocks
\(\zeta^{\pm a_i'}J_2(1)\), and \(Q_0\) has each seventh root once.
\end{lemma}

\begin{proof}
Set \(a_i'=1\) except possibly at the last cusp. We need real matrices
of prescribed elliptic traces whose product can be canceled by the
handle commutators. For two rotations of angles \(\theta,\phi\in(0,\pi)\)
we can realize all product traces in
\begin{equation}\label{rot}
 (-\infty,2\cos(\theta+\phi)]\ \cup\
              [2\cos(\theta-\phi),\infty).
\end{equation}
Indeed conjugate the second rotation by \(\diag(t,t^{-1})\) and allow
either sign for its angle. The product trace is
\(2\cos\theta\cos\phi\pm(t^2+t^{-2})\sin\theta\sin\phi\).

Suppose first that \(g=0\) and \(n=3\). When neither of the first two
circles is a cone of order two, both angles are at most \(\pi/3\).
The first interval in \eqref{rot} contains every number at most \(-1\).
For the last trace choose \(a_b'=1\) if \(\epsilon_b=-1\), and
\(a_b'=3\) otherwise. In either case the trace is at most \(-1\).
If one angle is \(\pi/2\), the other is at most \(\pi/3\), since
the disk with two order-two cones has Euler characteristic zero.
Both signs of every trace of absolute value at least \(\sqrt3\)
are available. Now \(a_b'=3\) works since
\(2\cos(\pi/7)>\sqrt3\). In each case take the last matrix to be the
inverse product.

For \(g=0\) and \(n\ge4\), make the product of the first \(n-2\)
matrices hyperbolic. The first pair can be treated by \eqref{rot}.
Given a hyperbolic partial product, diagonalize it over \(\R\). The
trace after multiplying by
\[
                 \mat{a}{1}{a(s-a)-1}{s-a}
\]
is a nonconstant affine function of \(a\), for any prescribed trace
\(s\) of the new factor. The final two matrices can have product of
the required hyperbolic trace by \eqref{rot}. A simultaneous real
conjugation gives the required inverse product.

For \(g>0\) choose all circle matrices to be rotations about the same
point. Choosing the sign of the last angle makes the product strictly
elliptic, since the two choices differ by an angle outside \(\pi\Z\).
Every such matrix is a commutator in \(\SL_2(\R)\). In fact
\[
 \tr\left[\diag(2,1/2),\mat{1}{1}{u}{1+u}\right]=2-\tfrac94u .
\]
Strictly elliptic matrices of the same trace are conjugate by
\(\GL_2(\R)\). Conjugate both factors of the commutator, and set the
remaining handles equal to the identity.

On each cone, \(F_{x_j}^{\alpha_j}=D_{x_j}^{\alpha_j}=-I\),
since both matrices have eigenvalues \(\exp(\pm\pi i/\alpha_j)\).
This proves descent. If a tensor product of two invertible matrices
is scalar, each factor is scalar, so projective faithfulness follows
from \(j\). The assertions at the cusps follow from the weights
\(6,4,2,0,-2,-4,-6\) of the sixth symmetric power and
\(\epsilon_i^2=1\).
\end{proof}

\subsection{Interpolation with a repeated root}
In a nontrivial fiber character, one cannot always assign a cone of
order seven all seven roots of its scalar power while keeping determinant
one. We accommodate one repeated eigenvalue by replacing the rank-one
perturbation of \eqref{rankone} by a rank-two perturbation.

\begin{lemma}\label[lemma]{interpolation}
Let \(D_*=\diag(d_0,d_0,d_1,\ldots,d_5)\) have determinant one,
with the six displayed values distinct and nonzero. If
\(\lambda^7r^2=1\) and \(r\ne1\), there is a rank-two idempotent
\(P_*\) over \(\C\) for which
\[
       \det\big(tI-\lambda(I+(r-1)P_*)D_*\big)=t^7-1 .
\]
\end{lemma}

\begin{proof}
Write \(P_*=AB\) with \(A\) of size \(7\times2\), \(B\) of size
\(2\times7\), and \(BA=I_2\). For the six eigenspaces put
\(M_i=B_i A_i\), taking the corresponding groups of columns of \(B\)
and rows of \(A\). Choose
\[
 M_i=\binom{a_i}{b_i}e_1^t\ (1\le i\le4),\qquad
 M_5=e_1e_2^t,\qquad M_0=I_2-\sum_{i=1}^5M_i .
\]
The five factorizations for \(1\le i\le5\) use one coordinate each. The double
eigenspace allows \(B_0=M_0,\ A_0=I_2\). Thus \(BA=I_2\) for all
values of the eight parameters.

Put \(x_i=\lambda d_i,\ h_i=(t-rx_i)/(t-x_i)\) and
\(L=\prod_{i=1}^4(t-x_i)\). By the matrix determinant lemma the
characteristic polynomial is
\[
 (t-x_0)^2(t-x_5)L\,\det\left(\sum_{i=0}^5 h_i M_i\right).
\]
Indeed the small determinant is that of
\(I_2-(r-1)B\lambda D_*(tI-\lambda D_*)^{-1}A\).
Expanding it gives
\[
 h_0^2+h_0\sum_{i=1}^4a_i(h_i-h_0)
          -(h_5-h_0)\sum_{i=1}^4b_i(h_i-h_0).
\]
The differences satisfy
\(
 h_i-h_0=(1-r)(x_i-x_0)t/((t-x_i)(t-x_0)).
\)
The four polynomials \(L/(t-x_i)\), \(1\le i\le4\), span the
polynomials of degree at most three. With \(H=(t-rx_0)(t-x_5)\),
the possible changes to the characteristic polynomial therefore span
\[
          tH\C[t]_{\le3}+t^2\C[t]_{\le3}=t\C[t]_{\le5}.
\]
For the equality, given \(R\) of degree at most five, choose a cubic
\(P\) with constant term \(R(0)/H(0)\) and cubic coefficient equal
to the coefficient of \(t^5\) in \(R\). Then \((R-HP)/t\) has degree
at most three. The leading and constant coefficients are already
\(1,-1\) by the determinant hypothesis. This proves the lemma.
\end{proof}

\subsection{Realizing all fiber characters}
\begin{proposition}\label[proposition]{regular}
There is a real representation \(Q\) of \(G\) of dimension \(49\)
whose restriction to each boundary group \(E\) is the regular module
of \(E/7E\), and whose \(z\)-fixed subspace is \(Q_0\) of
\cref{companion}.
\end{proposition}

\begin{proof}
We construct complex modules \(Q_k\) of dimension seven for
\(k=1,2,3\) with \(z=\zeta^k I\) and characteristic polynomial
\(t^7-1\) on each \(c_i\). Use their conjugates for \(-k\).
Together with \(Q_0\) these give a real module with the asserted
restriction, since the two commuting boundary matrices are semisimple
and every joint character occurs once.

If \(g>0\) or \(b\ge2\), represent a cone by
\(\diag(s,s,s,s,s,s,s^{-6})\), where \(s^{\alpha_j}=\zeta^{ka_j}\).
This has determinant one and the correct power. For \(g>0\) take
each boundary matrix diagonal with the seven required eigenvalues.
The diagonal correction to the product has determinant one. It is a
commutator \([H,P]\) for \(P\) a seven-cycle permutation matrix and
\(H\) diagonal, by solving successively for the ratios of neighboring
entries. For genus zero use the same diagonal assignment on all
boundary circles except the last two. If the remaining product
required on those circles is \(D_1\), assign \(D_1P,P^{-1}\) there.
Both have the required characteristic polynomial because the product
of the seven weights around the cycle is one.

We are left with a disk with \(m\ge2\) cones. If every \(\alpha_j\)
is prime to seven, twist \(Q_0\) by the character sending \(z\) to
\(\zeta^k\), \(x_j\) to \(\zeta^{ka_j/\alpha_j}\), with division
modulo seven, and \(c\) to the value forced by \eqref{presentation}.
The twist merely permutes the boundary eigenvalues.

Suppose now that some cone order is divisible by seven. We separate
the cones into two nonempty collections. The first will have product
\(D_*\) as in \cref{interpolation}, and the second will have product
\(\lambda(I+(r-1)P_*)\). We describe the choices explicitly.

\smallskip
\noindent\emph{First collection.}
If the orders are not all seven, select one cone of order \(\alpha\)
divisible by seven so that some other cone has order different from
seven. This is possible even if there is just one order different
from seven, by selecting one of the other cones in that case.
Write \(a\) for its Seifert exponent. We need \(D_*^\alpha=\zeta^{ka}I\).

If \(\alpha=7\), the product of all seven roots is
\(\zeta^{ka}\ne1\). Omit one root and repeat the root obtained from it
by multiplication by \(\zeta^{-ka}\). This gives determinant one and
the required multiplicities. If \(\alpha>7\), label the roots by a
fixed root times successive powers of a primitive \(\alpha\)-th root
of unity. Use index zero twice and five distinct indices from
\(1,\ldots,\alpha-1\). Their sums realize all integers from \(15\) to
\(5\alpha-15\), by increasing the indices from the rightmost to the
leftmost, one unit at a time. This interval meets every residue class
modulo \(\alpha\). The seventh power of the fixed root is an
\(\alpha\)-th root of unity, so we can obtain determinant one.

If all orders are seven, separate the cones into two nonempty
collections with both exponent sums nonzero modulo seven. Indeed, if
every singleton has complement of sum zero, all exponents are the
same nonzero residue \(a\) and \(m\equiv1\bmod7\). Take two cones
for the first collection, giving sums \(2a,-a\). Construct \(D_*\)
using the sum of the first collection in place of \(a\).
Use scalar seventh roots of the prescribed powers for all but one
cone of this collection, and divide \(D_*\) by the product of these
scalars for the remaining cone. Only the product of this collection
needs determinant one.

\smallskip
\noindent\emph{Second collection.}
For each remaining cone choose \(t_j^{\alpha_j}=\zeta^{4ka_j}\)
and put
\[
 Y_j=t_j^2\big(I+(t_j^{-7}-1)P_*\big),\qquad
       \lambda=\prod_j t_j^2,\qquad r=\prod_j t_j^{-7}.
\]
On \(\ker P_*\) and \(\im P_*\), of dimensions five and two,
the actions are by \(t_j^2\) and \(t_j^{-5}\), respectively.
The two scalars coincide if \(t_j^7=1\), a possibility that
does not affect the calculation.
Since \(8\equiv-20\equiv1\bmod7\), the prescribed powers hold, and
\(\det Y_j=1\). We have \(\lambda^7r^2=1\). If any of these orders
differs from seven, varying that root allows \(r\ne1\), since its
order parameter \(\alpha_j\ge2\) does not divide seven. If all orders
in the original list are seven, the second exponent sum ensures
\(r\ne1\).

Now choose \(P_*\) by \cref{interpolation}. The \(Y_j\) commute.
After moving the scalar factors and cyclically permuting, the product
of the cone matrices is conjugate to the matrix of that lemma.
The boundary matrix is its inverse times \(\zeta^{kh}\), and thus
has the full set of seventh roots as its spectrum. This finishes the
last case.
\end{proof}

\section{The vertex representation and the topological reduction}\label{sec:assemble}

\subsection{Real peripheral modules}
Fix an end \(i\) of a piece \(v\), and write the other fiber as
\(z_w=c_i^{p_i}z_v^{q_i}\). Let \(r_i=-q_i/p_i\), using zero on
unpaired boundaries. Take \(P=P(1,\mathbf r)\) from \cref{five}
and write \(P_{\R}\) for its underlying real representation, of
dimension ten. Define a real representation of the original vertex group by
\begin{equation}\label{vertex}
                   \cL=(U\oplus P_{\R})\otimes_{\R} Q .
\end{equation}
It has dimension \(14\cdot49=686\). If \(\cL(g)=I\), then \(U(g)\)
is scalar, so \(g=z^n\) by \cref{companion}. Now \(U(g)=I\), whence
\(Q(g)=I\) and \(P(g)=I\). Since \(P(z^n)=T(n)\), we have \(n=0\).

Here is the reason for using the regular module of the entire boundary
lattice. Over \(\C\), let \(L_\chi\) be the simultaneous generalized
character spaces of \(L=U\oplus P_{\R}\) on \(E\). All characters
belong to \(\cT_E\). In the total character \(\theta\), the tensor
product has space
\[
             \bigoplus_{\chi\in\cT_E}
                        L_\chi\otimes Q_{\theta\chi^{-1}} .
\]
Each second factor is a line. After removing \(\theta\) the resulting
unipotent module is therefore the sum of the unipotent parts of
\emph{all} \(L_\chi\). By \cref{companion} the geometric summand gives
two chains with parameter \(s\) on \(c_i^s z_v^t\). The complexification
of \(P_{\R}\) is \(P\oplus\overline P\). By \eqref{normal} it contributes
two chains with parameter \(t+r_i s\), and six trivial dimensions.
In the dual fiber coordinates these parameters are \(p_i\lambda_w\)
and \(\lambda_v\). Rescale each geometric chain to use the logarithm
of \(z_w\) on its unipotent part. This gives \eqref{standard}. The
trivial-character part is real and its chains may be chosen over \(\R\).
In particular, after removing the common character \(\theta\), the
two descriptions of the same fourteen-dimensional space are
\[
 \begin{array}{c|ccc}
   & J(\lambda_v)^{\oplus 2}&J(\lambda_w)^{\oplus 2}&\one^{\oplus 6}\\ \hline
   \text{end at }v & \text{auxiliary} & \text{geometric}& \text{auxiliary}\\
   \text{end at }w & \text{geometric} & \text{auxiliary}& \text{auxiliary}
 \end{array}
\]
Here the last column records the middle spaces of the two copies of
the translation module. The shear in \cref{combine} uses only the first
two columns and only for \(\theta=1\).

\subsection{The transition matrices}
We verify the marking required in \cref{combine}. On the geometric
summand the fiber acts trivially in \(U\), so the trivial-character
part is contained in \(U\otimes Q_0\). Work temporarily over \(\C\).
For each cusp let \(\ell_i\) span the unique eigenline
of \(F_{c_i}\), with eigenvalue \(\epsilon_i\). Choose eigenvectors \(d_i^+,d_i^-\) of \(D_{c_i}\),
with dual basis \(\delta_i^+,\delta_i^-\). The two lines in
\(D\otimes\Sym^6D\) that cancel the sign of \(F_{c_i}\) are
\[
        d_i^\sigma\otimes(d_i^\sigma)^6,\qquad \sigma\in\{+,-\}.
\]
Indeed the sums of a weight \(\pm1\) with a weight of \(\Sym^6\)
are odd and the only multiples of seven among them are \(\pm7\),
each occurring once. The corresponding dual functionals are
\(\delta_i^\sigma\otimes(\delta_i^\sigma)^6\).
On the first factor the chain operator is
\(p_i(\epsilon_i F_{c_i}-I)\). Its first vector is proportional to
\(\ell_i\), and its last-coordinate row is proportional to
\(\det(\ell_i,\cdot)\).

For a vertex element \(g\), choose a lift \(\gamma\in\Pi\) of its
base projection. Up to multiplication on the two sides by nonsingular
diagonal matrices, the geometric matrix of \cref{combine} is
\begin{equation}\label{detection}
 \det(\ell_i,F_\gamma\ell_j)
 \left((\delta_i^\sigma D_\gamma d_j^\tau)^7\right)_{\sigma,\tau=\pm}.
\end{equation}
The expression uses the same lift in both factors, and the tensor
product descends to the base. The matrix inside the entrywise seventh
power is invertible, so the displayed matrix factor is nonzero.
Different cusps lie in distinct orbits of parabolic fixed points.
The stabilizer of a chosen lift is the full peripheral cyclic subgroup,
whose inverse image in \(G\) is \(P_i\). Hence the first factor vanishes
exactly for \(i=j,\ g\in P_i\).

The nonvanishing just proved is independent of the choice of real
chain bases. More explicitly, the first vectors span the image of the
nilpotent operator on the two geometric chains, and the rows span the
annihilator of that image in the dual of those chains. Both spaces
are defined over \(\R\). A zero real pairing matrix would remain zero
after complexification. For the auxiliary chains the corresponding
columns lie in the realification of the fixed first line of \(P\)
tensored with \(Q\), and the rows have first factor in the realification
of the fixed last-coordinate row. This follows from the unitriangular
changes of basis in \cref{translate}, which fix both. Their pairing
through any vertex element is zero, even with distinct ends.
Mixed pairings vanish by the global direct sum in \eqref{vertex}.
This proves all the assertions required by \cref{combine}, and hence
the bound \(686\) in \cref{main}. For a graph with a single vertex
and no edges, the faithful vertex representation alone suffices.

\subsection{A single Seifert manifold}\label{sec:single}
We include a uniform argument for the case of an empty splitting to
avoid any dependence on the index of a surface subgroup of an orbifold
group. We use the standard descriptions of Seifert fibrations and
two-orbifolds in \cite[Sections~2--4, especially Theorem~2.3 and
Lemma~3.2]{Scott}. Passing to the orientation cover of the
base costs at most a factor of two and makes the fiber central. We can
double a piece with boundary by the identity, preserving its Seifert
fibration. Folding is a retraction, so it is enough to consider a closed
orientable base orbifold.

If the underlying surface has genus at least one, use the usual
three-dimensional Heisenberg matrices. Map \(z\) to \(I+E_{13}\),
each \(x_j\) to \(I+(a_j/\alpha_j)E_{13}\), and the first two handle
generators to \(I+dE_{12},I+E_{23}\), with
\(d=h-\sum a_j/\alpha_j\). The other handles act trivially. A direct
sum with a faithful representation of the base group detects the
whole group. The base is hyperbolic, with its three-dimensional
holonomy, or a torus, with a translation representation.

For a hyperbolic cone sphere remove disks about the cone points.
The proof of \cref{translate} applies unchanged: the punctured
surface still has boundary, and the only prescribed translations
are the cone translations \(a_j/\alpha_j\), with \(k=1\).
For \(s\ge1\) let \(W_s=\Sym^{2s}j\) for the uniformizing holonomy.
This module is faithful and has no invariant vectors or covectors
by Zariski density. An elliptic of order \(\alpha\) has fixed
dimension \(1+2\lfloor s/\alpha\rfloor\), by counting the weights
divisible by \(\alpha\) in \(-s,\ldots,s\). For at least four cones
take \(s=1\) in \eqref{dimension}. For a triple with ordered
multiplicities, the possibilities dominate one of
\((2,3,7),(2,4,5),(3,3,4)\) coordinatewise. Take respectively
\(s=5,3,5\). In each case \(\dim\Hp(W_s)\ge2\), so dimension at
most thirteen suffices.

For a Euclidean base take the preimage of the translation lattice,
of index at most six, and apply the torus argument. For a spherical
base the rotation group has a cyclic subgroup of index at most twelve
by the classification of finite rotation groups. Bad orientable
two-orbifolds have cyclic orbifold group. In either case the preimage of
the cyclic group is abelian, generated by a lift and the central fiber.
A two-generator finitely generated abelian group embeds in
\((\C^\times)^2\), hence in \(\GL_4(\R)\). These bounds are all
within \cref{main}, including the indices. Here and below we use that
induction of a faithful representation from a subgroup of index \(d\)
is faithful and multiplies dimension by \(d\). An element in the kernel
must fix all cosets and act trivially on the identity coset summand.

\subsection{Removing the exceptional pieces}
Choose a Seifert splitting with the fewest cutting tori. If the splitting
is nonempty, each piece has boundary. The only orientable pieces with
nonnegative base Euler characteristic are a solid torus, a product
\(T^2\times I\), and the orientable twisted interval bundle over a
Klein bottle. See \cite[Section~4 and Appendices~B--D]{Neumann}
for its two Seifert fibrations and the double-cover reduction.
We give the version needed here, which allows self-gluings and
requires no sign condition on fiber intersections. A solid torus cannot meet an incompressible
cutting torus. A product can be suppressed unless it closes up into a
torus bundle. Two twisted bundles joined to one another give a manifold
double covered by a torus bundle. For a torus bundle use the embedding
\[
       \Z^2\rtimes_A\Z\longrightarrow \GL_4(\R),\qquad
       (v,n)\longmapsto \mat{A^n}{v}{0}{1}\oplus (2^n).
\]

Suppose there is a piece with negative base Euler characteristic.
Call these pieces ordinary. Two incident ordinary pieces have distinct
fiber slopes, since a fiber-preserving gluing would reduce the number of
cuts. The same argument applies to a self-gluing. Each remaining twisted
bundle is a leaf. Write it as
\[
 \big((\R/\Z)^2\times[-1,1]\big)/
       \big((x,y,t)\sim(x+1/2,-y,-t)\big).
\]
The product double cover identifies the two ends, in the original
boundary coordinates, by a map with linear part \(A_*=\diag(1,-1)\).
Both eigenlines are possible Seifert fiber slopes of the twisted bundle.
The \(y\)-circles give base a M\"obius band, while the \(x\)-circles
give a disk with two cone points of order two. By minimality the
neighboring ordinary fiber is on neither eigenline. Here we use that a
torus map matching fiber slopes can be isotoped to a fiber-preserving
affine map.

Take the base orientation character on every ordinary piece and the
character of the product double cover on each twisted bundle. All are
zero on the incident tori. Assigning zero to the stable letters thus
gives a single homomorphism to \(\Z/2\). In the cover corresponding to
its kernel, the ordinary pieces have orientable base and oriented fiber.
Suppress each lifted product. The two resulting slopes have directions
\(v,A_*v\), which are distinct by the eigenline observation. The
previous ordinary gluings lift with degree one on each torus and retain
distinct slopes. Applying the bound \(686\) and inducing back proves
\cref{main}.

\section{Sharpness for a unipotent boundary}\label{sec:sharp}

We now return to the marked problem in \cref{sharp}. The underlying
cohomology accounts for two different thresholds. For algebraic
representations of the uniformizing \(\PSL_2\) the first useful
symmetric power in the worst case has dimension eleven. Allowing an
extension of two smaller systems lowers that dimension to six.

\subsection{From two short chains to one long chain}
For \(W_s=\Sym^{2s}j\), \(s\ge1\), the fixed dimension at each cusp
is one. The non-elementary holonomy is Zariski dense in
\(\PSL_2\), so each \(W_s\) is absolutely irreducible and has no
invariant vectors or covectors. Thus
\begin{equation}\label{symdim}
 \dim\Hp(W_s)=(2g-2+m+b)(2s+1)-b-
                       \sum_j(1+2\lfloor s/\alpha_j\rfloor).
\end{equation}
In particular \(s=5\) works uniformly. For positive genus the
right side is at least ten. For a sphere with at least three boundary
components it is at least eight, and for two boundary components
there is at least one cone, giving at least four. For a disk with
at least three cones the bound is six. With two cones their orders
dominate \(2,3\), giving at least \(11-5-3-1=2\).
For the disk with orders \(2,3\), formula \eqref{symdim} becomes
\[
              2(s-1-\lfloor s/2\rfloor-\lfloor s/3\rfloor).
\]
It vanishes for \(1\le s\le4\). The first nonzero case is the familiar
two-dimensional space of cuspidal classes for the modular group
with coefficients in \(\Sym^{10}\), for which Brown gives an explicit
rational basis \cite[Section~8.2]{Brown}. Complete reducibility and
the classification of finite-dimensional \(\mathfrak{sl}_2\)-modules
show that adjoining smaller algebraic summands cannot help. Indeed the
trivial module also has zero parabolic cohomology on the three-holed
sphere, and the kernel defining \(\Hp\) commutes with direct sums.

Set \(W=W_1\), with matrices \(P_g\), and give \(\End_0(W)\) the
conjugation action. Its dual has no fixed vector by the trace pairing
and absolute irreducibility of \(W\). Hence restriction of
\(H^1(S;\End_0(W))\) to the boundary is surjective. Prescribe zero
on the cone circles. At each cusp use a basis with
\(P_c=I+E_{12}+E_{23}\) and prescribe the class of \(E_{31}\) in the
coinvariants. Choose a cocycle \(u\) with these restrictions and set
\[
            B_g=\mat{P_g}{u(g)P_g}{0}{P_g}.
\]
This is a representation. A local coboundary change amounts to
conjugating by an upper block unitriangular matrix. Thus the cone
matrices are conjugate to two copies of \(P_x\), giving descent to
\(\Gamma\). At each cusp we can take the upper right block to be
\(E_{31}P_c\). Writing \(M=P_c-I\), we have
\[
          (B_c-I)^5=\mat{0}{M^2E_{31}P_c M^2}{0}{0}
                    =\mat{0}{E_{13}}{0}{0},\qquad (B_c-I)^6=0.
\]
In particular the middle module \(V\) is a nonsplit self-extension
of \(W\). Both \(V\) and \(V^*\) have zero invariant space. Since
each cone has fixed dimension two and each cusp fixed dimension one,
\[
        \dim\Hp(V)=12g-12+4m+5b=2\dim\Hp(W)+b>0.
\]
Apply \cref{translate} with \(k=1\). The middle module is faithful on
the base because its submodule \(W\) is. The fiber translation detects
the kernel of projection to the base, proving the existence assertion of
\cref{sharp}. For the modular group the parabolic space here is a line.
The pairing used in the translation lemma is with the \emph{dual}
module, so this causes no degeneracy.

\subsection{Relative splitting for the modular group}
The bound on Jordan length is independent of dimension.
Deloro \cite[Theorem~1]{Deloro} shows that if \((u-I)^5=0\) for
every unipotent \(u\in\SL_2(\Z)\) acting on a rational module,
then the module admits a filtration whose successive quotients are
direct sums of symmetric powers of degrees at most four. We need a splitting statement for extensions that split on a
parabolic subgroup. A direct averaging identity gives the required
statement without assumptions on the composition factors.

\begin{lemma}\label[lemma]{vanish}
Let \(V\) be a finite-dimensional vector space over a field of
characteristic zero with an action of
\(\langle X,Y\mid X^2=Y^3=1\rangle\), with cusp \((XY)^{-1}\).
If \((XY-I)^5=0\) on \(V\), then \(\Hp(V)=0\).
\end{lemma}

\begin{proof}
A parabolic cocycle determines an extension of the trivial line by
\(V\) with matrices \(\left(\begin{smallmatrix}B_g&a_g\\0&1\end{smallmatrix}\right)\).
Work on this extension, writing \(X,Y\) for the operators, \(R=XY\),
and \(\pi\) for the projection to the trivial line. Since the extension
splits on the cusp, \((R-I)^5=0\) still holds and there is \(v\) with
\(Rv=v,\ \pi(v)=1\). We construct a global invariant lift of 1.

Put \(u_j=R^jXv,\ d_j=R^jXu_2\) for \(j\in\Z\), and set
\[
 A=u_1+u_{-1},\quad B=u_2+u_{-2},\quad
 Q=d_{-1}+d_2,\quad H=d_{-2}+d_3.
\]
To find an \(X\)-fixed lift we apply \(I+X\) to the five vectors
\(v,A,B,Q,H\). Their defects under \(R\) lie in the span of four
differences. More precisely, with
\[
 \mathcal D=(u_1-u_0,\ u_2-u_{-1},\ d_2-d_0,\ d_3-d_{-1})
\]
as a row of vectors, we have
\begin{equation}\label{avg}
 (R-I)(I+X)(v,A,B,Q,H)=\mathcal D
 \begin{pmatrix}
 1&-2&-10&30&430\\
 0&2&4&-20&-260\\
 0&0&1&3&35\\
 0&0&0&2&8
 \end{pmatrix}.
\end{equation}
The matrix annihilates \((-268,136,-23,-4,1)^t\). Hence
\[
              e=(I+X)(-268v+136A-23B-4Q+H)
\]
is fixed by \(R,X\), and thus by \(Y\). Since \(\pi(e)=-96\), the
vector \(-e/96\) splits the extension.

For completeness we give the reductions for \eqref{avg}. We have
\(XR^{\pm1}X=R^{\mp1}XR^{\mp1}\), since \((XR)^3=I\). Thus
\[
 \begin{gathered}
 Xu_0=v,\quad Xu_{\pm1}=u_{\mp1},\quad Xu_2=d_0,\quad
 Xu_{-2}=d_1,\quad Xd_0=u_2,\quad Xd_1=u_{-2}.
 \end{gathered}
\]
Both sequences \(s=u,d\) satisfy
\[
 s_{j+5}=5s_{j+4}-10s_{j+3}+10s_{j+2}-5s_{j+1}+s_j .
\]
In particular
\[
 \begin{aligned}
 Xd_{-1}&=RXu_3=5d_1+d_2-10u_0+10v-5u_2,\\
 Xd_2&=R^{-1}Xu_{-3}=5d_0+d_{-1}-10u_0+10v-5u_{-2}.
 \end{aligned}
\]
These identities give the first four columns. For the last one use
\[
 \begin{aligned}
 (R-I)Xd_3&=X(R^{-1}Xd_2-d_3)\\
   &=X(5d_{-1}+d_{-2}-10u_{-1}+10v-5u_{-3}-d_3).
 \end{aligned}
\]
Substitute \(d_{-2}-d_3=-5d_2+10d_1-10d_0+5d_{-1}\) and the
recurrence for \(u_{-3}\). This gives
\[
 (R-I)Xd_3=35u_{-2}+25u_{-1}-40u_0+40u_1-60u_2
             -5d_{-1}-30d_0+25d_1+10d_2 .
\]
Using \(H=2d_3-5d_2+10d_1-10d_0+5d_{-1}\) gives the last
column as stated. The identities require no independence of the
vectors in \(\mathcal D\).
\end{proof}

\begin{proof}[Proof of the lower bound in \cref{sharp}]
Write \(x^2=z^a,\ y^3=z^{a'},\ xyc=z^h\).
Suppose only that \(z\) acts by \(T(1)\) and, in the same basis,
\(c\) acts by \(\diag(1,C,1)T(r)\) for a unipotent \(C\).
The centralizer of \(N\) consists of upper block triangular matrices
with identical first and last diagonal entries. These entries give a
character \(\chi\) with \(\chi(z)=\chi(c)=1\). Since
\(\chi(x)^2=\chi(y)^3=\chi(x)\chi(y)=1\), it is trivial. The middle
action factors through the modular group. If \((C-I)^5=0\),
\cref{vanish,translate} force \(r=h-a/2-a'/3\). In particular no
representation of dimension at most seven realizes any other value.
\end{proof}

\subsection{Why the smallest marked module does not detect a crossing}
Consider an eight-dimensional representation as in the preceding proof
with \(r\ne h-a/2-a'/3\). Its middle module has one cusp block of
size six. We claim that for any peripheral fixed row \(\phi\) and
column \(x_0\),
\begin{equation}\label{silent}
                      \phi\rho(g)x_0=0\qquad(g\in G).
\end{equation}
It is enough to work over \(\C\). First, the middle module \(V\)
must be reducible. Otherwise \eqref{dimension} applied to \(\End V\)
bounds the sum of the three centralizer dimensions by \(36+2\).
The determinants of \(X,Y\) are both one because their orders divide
two and three and the product is unipotent. The multiplicity of
\(-1\) in \(X\) is even. Thus the three dimensions are at least
\(20,12,6\), respectively, and equality holds throughout. The
multiplicity partitions at \(X,Y\) are \((4,2)\) and \((2,2,2)\).

On \(\Sym^2 V\) the fixed dimensions of \(X,Y\) are then \(13,7\).
The cusp fixes at least two vectors. Indeed for the first three vectors
of a chain for \(\log C\), with \((\log C)v_i=v_{i-1}\) and \(v_0=0\),
these are \(v_1^2\) and \(2v_1v_3-v_2^2\).
Their total fixed dimension count exceeds \(21\), so \eqref{dimension}
forces an invariant symmetric tensor in \(\Sym^2 V\) or its dual.
Irreducibility gives a nondegenerate invariant symmetric form, taking
the inverse if necessary. But \(L=\log C\) is skew-adjoint for this
form, since \(\exp(tL)\) preserves it for all integers \(t\) and hence
identically. For a cyclic vector \(v\), \(L^5v\) is orthogonal to
\(v,Lv,\ldots,L^5v\), a contradiction.

Every nonzero proper submodule \(V'\) now satisfies
\(\ker(C-I)\subset V'\subset\im(C-I)\), by the single Jordan block.
The fixed column has zero last coordinate and middle component in \(V'\).
The fixed row has zero first coordinate and kills \(V'\). This proves
\eqref{silent}. In contrast, the thirteen-dimensional construction with
\(W_5\) has geometric pairing proportional to
\(\det(\ell_i,F_\gamma\ell_j)^{10}\). A local unitriangular splitting
only adds a first coordinate to the column and a last coordinate to
the row. The difference between the two constructions is therefore
visible in the precise matrix entry used in \cref{combine}.

\section{A spectral obstruction in homology spheres}\label{sec:separation}

\subsection{The gluing and its metric}
Let \(a,b\ge2\) be coprime and put \(n=ab\). We describe the piece
\(X=X(a,b)\) with its marking, keeping track of the cost of a
triangulation for later use. Choose \(c,d\in\Z\) with \(ad-bc=1\).
Start with a pair of pants times a circle, write \(q_1,q_2,\mu\) for
the oriented boundary curves of a section, and \(f\) for the circle
factor. Using additive notation on tori, fill along
\[
                       a q_1-cf,\qquad b q_2+df .
\]
This gives a Seifert space over the disk with cone orders \(a,b\).
The unfilled torus has basis \(\mu,f\). In the group one has
\[
       \pi_1 X=\langle x,y\mid x^a=y^b\rangle,\quad f=x^a=y^b,\quad
       q_1=x^c,\quad q_2=y^{-d},\quad \mu=y^d x^{-c}.
\]
Indeed the slope relations in the two peripheral lattices are
primitive, giving the displayed generators \(x,y\) of the two cyclic
quotients. Thus \(H_1(X;\Z)\) is infinite cyclic, generated by
\([\mu]\), with \([f]=n[\mu]\). This is the usual torus knot exterior
description. Filling along \(\mu\) gives a Seifert fibration over the
sphere with two exceptional fibers, hence a union of two solid tori.
It has trivial first homology, so is \(S^3\), and the filling core
is a regular fiber on the Heegaard torus of multiplicities \(a,b\).
Only the marked description above will be used.

Take two copies and reverse the orientation of the second, retaining
the markings. Set \(\lambda_i=f_i-n\mu_i\). Form \(M(a,b)\) by
\begin{equation}\label{splice}
 \mu_1=\mu_2,\qquad \lambda_1=\lambda_2+\mu_2,\qquad
 \text{or equivalently}\qquad f_2=f_1-\mu_1,\quad f_1=f_2+\mu_2.
\end{equation}
The matrix has determinant one in the original markings, giving the
required orientation reversal. The Mayer--Vietoris sequence kills
both meridians, so this is an integral homology sphere.
The two pieces, being nontrivial knot exteriors, are irreducible
with incompressible boundary. Gluing along this boundary preserves
irreducibility and the gluing torus is incompressible. Neither piece
is a solid torus, a torus product or the twisted interval bundle over
the Klein bottle: its group surjects onto the non-virtually-abelian
group \(C_a*C_b\). The fiber slope is therefore unique on each side.
The slopes in \eqref{splice} intersect once, so this is precisely the
JSJ torus by \cite[Theorem~1.5.2 and Proposition~1.6.2]{AFW}.
In particular \(f_1,f_2\) have infinite order. The construction in
\cref{main} gives \(m_{\R}(\pi_1 M(a,b))\le686\).

\begin{lemma}\label[lemma]{metric}
The manifold \(M(a,b)\) admits a smooth metric of nonpositive
sectional curvature.
\end{lemma}

\begin{proof}
Write \(m_1=f_1-\mu_1,\ m_2=f_2+\mu_2\), so the gluing interchanges
the \(m\)- and \(f\)-directions. Put
\[
  \delta_1=1-1/n,\quad \delta_2=1+1/n,\quad
  L_i=\delta_i^{-1/2},\quad
  h_i=\sqrt{L_{3-i}^2-\delta_i^2 L_i^2}.
\]
Both radicands are positive since \(\delta_1\delta_2<1\).

Give the base of the \(i\)-th piece a nonpositively curved metric
with geodesic boundary of length \(h_i\) and a flat product collar.
Start with a hyperbolic disk with two cones and geodesic boundary,
obtained by doubling a quadrilateral with angles
\(\pi/a,\pi/b,\pi/2,\pi/2\) along the three sides other than the
side joining the right angles. In a collar replace the derivative of
the warping function \(\cosh t\) by \(\chi(t)\sinh t\), where \(t\)
is inward distance and \(\chi\) increases smoothly from zero to one,
constant near the endpoints. Integrating back from the interior edge
gives a positive convex function, constant near the boundary. Rescale.

Use the product of the orbifold universal cover of this base with
\(\R\). Let \(\pi_1 X_i\) act by the base action and by translation
through the real character \(\mu_i\mapsto L_i/n\). The kernel of the
base action translates by \(L_i\Z\). Over a cone of order \(a\) or
\(b\) its stabilizer downstairs lifts to a cyclic group acting by
translations of step \(L_i/a\) or \(L_i/b\), respectively. The action
is therefore free and proper. This gives precisely the marked piece:
over the pair of pants the bundle is trivial, and the indicated lifts of
\(q_1,q_2,\mu\) are represented by a section. Indeed, their differences
from the boundary classes of any section are integral multiples of
\(f\) whose coefficients sum to zero, by the product relation and the
infinite order of \(f\). A map from the pair of pants to the circle
with these boundary degrees changes the section as required.
In this marking the meridians of the two filled tori are exactly the
two primitive slopes above, as is seen by taking the cone powers.

On the flat boundary the vectors for \(m_i,f_i\) are
\((\pm h_i,\delta_i L_i)\) and \((0,L_i)\). Their lengths are
\(L_{3-i},L_i\), and their inner product is one. The Gram matrices
match under the interchange, so the affine gluing is an isometry.
The product collars give a smooth metric across the seam.
\end{proof}

\subsection{A random walk on joint eigenspaces}
For simple graphs the next estimate is the normalized spectral gap
bound in Kurasov \cite[Theorem~24.13, (24.56)]{Kurasov}, since the
normalized Laplacian is similar to \(I-P\). We give the Euler circuit
proof allowing parallel edges. This matters here because an eigenspace
of dimension \(w\) contributes \(w\) edges.

\begin{lemma}\label[lemma]{walk}
Let \(P\) be the transition matrix of simple random walk on a
connected loopless undirected multigraph with \(D\ge1\) edges,
counting multiplicity. Every eigenvalue \(\eta\ne1\) satisfies
\(\eta\le\cos(\pi/D)\).
\end{lemma}

\begin{proof}
Take a real eigenfunction \(u\) for \(\eta\), orthogonal to constants
in the degree measure. Replace each edge by its two opposite arcs
and take an Euler circuit. The values \(v_0,\ldots,v_{2D-1}\) of
\(u\) along this circuit have sum zero, since each vertex occurs
as a departure point as many times as its degree. With cyclic indices,
\[
 \frac{\sum_j v_jv_{j+1}}{\sum_j v_j^2}
   =\frac{\sum_x\deg(x)u(x)(Pu)(x)}{\sum_x\deg(x)u(x)^2}=\eta .
\]
The Fourier modes on \(\Z/(2D)\) diagonalize the average of the two
shifts with eigenvalues \(\cos(\pi k/D)\). The constant mode is
absent, which proves the estimate.
\end{proof}

\begin{proposition}\label[proposition]{spectral}
Put \(D(n)=\pi/\arcsin(1/n)\). In any representation of
\(\pi_1 M(a,b)\) of dimension less than \(D(n)\) over any field,
both \(f_1,f_2\) are quasi-unipotent.
\end{proposition}

\begin{proof}
Pass to an algebraic closure. The commuting fiber matrices admit
simultaneous generalized eigenspaces of dimensions \(w_{ij}\), with
distinct eigenvalues \(\alpha_i\) for \(f_1\) indexing the rows and
\(\beta_j\) for \(f_2\) indexing the columns. Put
\(r_i=\sum_j w_{ij}\) and \(s_j=\sum_i w_{ij}\).
The whole \(i\)-th row is invariant under the first piece group since
\(f_1\) is central in it. The determinant on this row is a character.
In \(H_1(X_1;\Z)\) one has \((n-1)[f_1]=n[f_2]\), and in the
second piece \((n+1)[f_2]=n[f_1]\). Taking row and column determinants
as in \cite[proof of Theorem~3.2]{DoubaCurves} gives
\[
 \alpha_i^{(n-1)r_i}=\prod_j\beta_j^{nw_{ij}},\qquad
 \beta_j^{(n+1)s_j}=\prod_i\alpha_i^{nw_{ij}} .
\]
If one of the eigenvalues has infinite order, their finitely generated
multiplicative group admits a nonzero homomorphism to \(\Z\).
Writing \(X_i,Y_j\) for the respective images gives
\begin{equation}\label{spectraleq}
 \frac1{r_i}\sum_jw_{ij}Y_j=(1-1/n)X_i,\qquad
 \frac1{s_j}\sum_iw_{ij}X_i=(1+1/n)Y_j .
\end{equation}
Make a bipartite multigraph with these rows and columns as vertices
and \(w_{ij}\) edges between \(i\) and \(j\). The function with values
\[
            \sqrt{n-1}\,X_i,\qquad \sqrt{n+1}\,Y_j
\]
is a random walk eigenfunction with eigenvalue
\(\sqrt{1-n^{-2}}\). On a component where it is nonzero,
\cref{walk} shows that the number of edges is at least
\(\pi/\arccos\sqrt{1-n^{-2}}=D(n)\). But the number of edges in the
entire graph is the dimension. This contradiction proves that all
eigenvalues are roots of unity, as required.
\end{proof}

\subsection{Faithful representations and fibered covers}
A quasi-unipotent matrix has finite order in positive characteristic
by taking a sufficiently large power of the characteristic after
killing the eigenvalues. A quasi-unipotent unitary matrix has finite
order by diagonalization. Thus \cref{spectral} gives both representation
bounds of \cref{separation}.

These dimensions are finite. By \cref{metric} and the Cartan--Hadamard
theorem, \(M(a,b)\) is aspherical. By Liu \cite[Theorem~1.1]{Liu},
the group
virtually embeds in a finitely generated right-angled Artin group.
By Davis and Januszkiewicz \cite[p.~230]{DJ} such an Artin group embeds
in a right-angled Coxeter group. The faithful geometric representation
of the latter is integral, since the off-diagonal entries of its
standard bilinear form are zero or \(-1\). The right-angled Artin group is also linear in every prime
characteristic \(\ell\). Start with the embeddings of the cyclic vertex groups using the
indeterminate in \(\F_\ell(t)^\times\), apply the graph product
theorem of Berlai and de la Nuez \cite[Theorem~A]{Berlai},
and pass to a fraction field. Induction gives the assertions for the
original group. For the unitary case use Douba
\cite[Corollary~1.4(i)--(ii) in the author's version]{DoubaProper}, which gives an embedding into a
compact Lie group for these closed aspherical nonpositively curved
three-manifolds. Compact Lie groups have faithful finite-dimensional
unitary representations.

Let \(\widehat M\) be a connected cover of degree \(d<D(n)\).
Every closed lift of a power of a regular fiber is torsion in
\(H_1(\widehat M;\Z)\). Otherwise a character of
\(\pi_1\widehat M\) into the unit circle takes that lift to an element
of infinite order. In the induced \(d\)-dimensional representation,
the corresponding power of the fiber preserves a coset line and acts
on it by this scalar, contradicting \cref{spectral}.

Suppose the cover fibers over the circle with connected fiber.
The base group \(C_a*C_b\) of each piece has a nonabelian free
subgroup of finite index: the kernel of the map to \(C_a\times C_b\)
acts freely on the Bass--Serre tree and has rank \((a-1)(b-1)\ge2\).
Free generators can be lifted to the piece group, and intersecting
with the covering subgroup preserves a nonabelian free subgroup.
Thus the closed orientable surface fiber must have genus at least
two, since sphere and torus bundles have virtually solvable groups.
If the fibration character kills a lifted Seifert fiber, it kills
a copy of \(\Z^2\): in the lifted piece choose a commuting element
with infinite-order base projection in the kernel of the character.
For example take the commutator of two lifts of free generators of
a nonabelian free subgroup in the base. This contradicts the absence
of \(\Z^2\) in the surface kernel. Thus no such cover fibers.
Existence of a finite fibered cover follows from Svetlov
\cite[Theorem~A]{Svetlov}. Finally \(D(n)>3n\) for \(n\ge6\),
since \(\arcsin x/x\) increases strictly on \((0,1)\) and takes
the value \(\pi/3\) at \(1/2\). This proves \cref{separation}.

\section{The field of definition}\label{sec:field}

\subsection{The arithmetic cost of a cone}
The obstruction of \cref{spectral} persists in characteristic zero
even when unipotent elements are allowed. Write \(\mu_\infty\) for
the group of roots of unity in an algebraic closure.

\begin{lemma}\label[lemma]{arith}
Let \(K\) have characteristic zero. If \(\pi_1 M(a,b)\) has a
faithful representation over \(K\) of dimension \(d<D(ab)\), then
\[
               [K(\zeta_a):K]\le 3^{d/3},
\]
where \(\zeta_a\) is a primitive \(a\)-th root of unity. If \(a\) is
a prime power, the right side can be replaced by \(d\).
\end{lemma}

\begin{proof}
Use \(x^a=f_1\) in the first piece. By \cref{spectral} all
eigenvalues of the matrix for \(x\) are roots of unity. Let \(h\)
be the least common multiple of their orders. The matrix for \(x^h\)
is unipotent, and is the unique unipotent \(a\)-th root of the matrix
for \(f_1^h\), by the finite logarithm and exponential series.
Thus \(x^h\) centralizes the first piece in the representation.
Faithfulness implies that its projection is central in \(C_a*C_b\).
The center of this free product is trivial and the projection of \(x\)
has order \(a\), so \(a\mid h\).

Take one eigenvalue \(\xi_j\) from each \(K\)-conjugacy class and put
\(s_j=[K(\xi_j):K]\). Each \(K(\xi_j)\) contains all conjugates of
\(\xi_j\), since they are powers of it. Their compositum contains a
primitive \(h\)-th root of unity. Hence
\[
       [K(\zeta_a):K]\le\prod_j s_j\le 3^{\sum_j s_j/3}\le3^{d/3},
\]
using \(s\le3^{s/3}\) for every positive integer \(s\). If \(a\)
is a prime power, one eigenvalue already has order divisible by \(a\).
\end{proof}

If \(m_K(\pi_1 M(a,b))\le d\) uniformly, fix \(a\) and choose \(b\)
coprime to it and sufficiently large. The lemma bounds all the
degrees \([K(\zeta_a):K]\) by \(3^{d/3}\). These extensions form a
directed system, by taking common multiples, so
\([K(\mu_\infty):K]\le3^{d/3}\). This proves necessity in
\cref{fields} without any assumption on the transcendence degree.
The use of homology spheres here ensures that the obstruction is
already present for torsion-free groups with trivial abelianization.

\subsection{Holonomy over the cyclotomic field}
Write \(L=\Q(\mu_\infty)\subset\C\) and \(L^+=L\cap\R\).
We need to choose the hyperbolic structures used above with some care.
Arbitrary Fenchel--Nielsen parameters would introduce extra
transcendental elements.

\begin{lemma}\label[lemma]{pants}
Let the base be an orientable surface of finite type without
boundary, with finitely many cone points, all punctures regarded as
cusps, and negative orbifold Euler characteristic.
It admits a complete hyperbolic structure of finite area with
holonomy in \(\PSL_2(L)\), up to conjugacy in \(\PSL_2(\C)\).
\end{lemma}

\begin{proof}
Replace each disjoint pair of order-two cone points by a geodesic
boundary circle, leaving at most one such cone point. This operation
on the signature preserves orbifold Euler characteristic. The
inverse geometric operation is to fold the circle by an
orientation-reversing isometric involution. Away from the fixed points
two half disks join to form a disk, and the two fixed points have angle
\(\pi\). Cut the resulting surface into pants, counting cones and
cusps as ends. Such a decomposition exists since the number of ends
plus twice the genus is greater than two. No pair of pants has two
order-two cones. Use length \(2\log 2\) on every geodesic cuff,
including those to be folded. The existence of hyperbolic pants with
these data follows by the generalized triangle construction
\cite[Section~13.3]{Thurston}; cusps correspond to ideal vertices.
In the case of a sphere with three ends and no geodesic cuff use
the double of the hyperbolic triangle.

Consider first pants with a geodesic cuff. Take lifts \(A,B\) of
the first two boundary elements to \(\SL_2(\R)\), with \(A\) the
geodesic element. The traces of \(A,B,AB\) lie in \(L^+\), since
the eigenvalues, up to sign, are \(2,1/2\), roots of unity or \(1,1\).
Take \(A=\diag(2,1/2)\). The diagonal entries of \(B\) are determined
by the last two traces. Its off-diagonal entries are nonzero by
non-elementarity. Positive diagonal conjugation makes the upper one
\(1\) or \(-1\), and the determinant gives the other. This realizes
the pants holonomy over \(L^+\) in the original orientation.

Every cuff can now be diagonalized by a matrix in \(\SL_2(L^+)\):
choose eigenvectors and scale one to make the determinant one.
Match two oriented cuff elements as inverses, interchanging the
eigenlines with
\(J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
if necessary. This is an orientation-preserving plane isometry
carrying the boundary axes with opposite orientations, hence glues
the two half collars on opposite sides with some real twist.
It provides either a conjugation along a tree edge or the stable
letter for an additional gluing. For a fold, in the diagonal coordinate
use the two half turns represented by \(J,J^{-1}A\). Both square to
\(-I\) and their product is \(A\). The first reverses the axis and
induces the required involution on the quotient circle. This realizes
all the identifications over \(L^+\).

For an isolated triangle with a cone, diagonalize its lift over
\(\C\) with the two distinct eigenvalues in \(L\). The same trace
calculation, setting the upper entry of the second matrix to one,
puts the pair over \(L\). For three cusps one may use the generators
\(\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)\) and
\(\left(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\right)\).
These are the only cases without a geodesic cuff. In every case the
assembled metric is complete with finite area, so its holonomy is
faithful.
\end{proof}

\subsection{One parameter suffices}
We show that the bound of \cref{main} holds over \(L(s)\) for one
indeterminate \(s\). Use the holonomy in \cref{pants}. On the free
group of a punctured base choose lifts as before. The companion
\(D\) can now be constructed over \(L\) by a simpler argument than the
real one. Use the traces in \cref{companion} with \(a_i'=1\) throughout.
For genus zero start with a diagonal first matrix. As long as the
current product is split with distinct eigenvalues, diagonalize it and
use the matrix in the proof of \cref{companion} with variable upper
left entry to prescribe the trace of the next product. For each \(2\le j\le n-2\), set the trace of the product of the
first \(j\) matrices to \(5/2\), with eigenvalues \(2,1/2\).
There is no such step if \(n=3\). Prescribe the trace of the
last matrix for the product of the first \(n-1\), and take the inverse
product for the last. For positive genus take all circle matrices
diagonal. The inverse of their product is \(\diag(u,u^{-1})\) with
\(u\) a root of unity, hence equals
\([\diag(v,v^{-1}),J]\) with \(v^2=u\) in \(L\).

The cohomological argument works over \(L\) by the same duality, or
by solving the defining linear systems over \(L\). In
\cref{five,interpolation,regular} only roots of unity and field
operations are needed. Use two copies of \(P\) in place of \(P_{\R}\)
and all seven \(Q_k\) over \(L\). The chain bases and the edge
intertwiners can be chosen over \(L\), since the characters split.
The calculation \eqref{detection} uses eigenvectors over \(L\) and is
unchanged by the possible change of complex coordinates in
\cref{pants}. Thus the nonzero transition matrices exist over \(L\).

All vertex generator matrices, edge maps and chosen bases together
use only finitely many entries, lying in a number field \(L_0\subset L\).
In \cref{combine} choose \(t\in L\) of degree greater than three over
\(L_0\), for instance a root of unity of sufficiently large prime order.
Every transition polynomial has degree at most three with coefficients
in \(L_0\), even though there are infinitely many vertex elements.
Thus the same \(t\) works for every reduced word. Keep \(s\)
indeterminate. This proves the asserted bound over \(L(s)\) for the
pieces with boundary and their gluings. In the single Seifert case
of \cref{sec:single} the same argument for the closed base uses
\cref{pants} and the even symmetric powers. The abelian embeddings
there can use roots of unity and multiplicatively independent positive
rational primes. All other operations in the reduction are rational
or induction.

If \(K\) contains a transcendental element and
\(e=[K(\mu_\infty):K]<\infty\), send \(s\) to such an element and
embed \(L(s)\) into \(K(\mu_\infty)\), since \(L\) is algebraic over
\(\Q\). Restriction of scalars gives the bound \(1372e\).
This completes the proof of \cref{fields}. For algebraic extensions
of \(\Q\), the necessity argument still applies. Specializing the final
shear at an algebraic value would have to preserve infinitely many
conditions of unbounded degree, and is not justified by this proof.

\subsection{Triangulation complexity}
Let \(\tau(M)\) be the minimum number of tetrahedra in a triangulation
of \(M\). We conclude with a family in which the quantitative
obstructions hold simultaneously.

\begin{corollary}\label[corollary]{exponential}
There is a sequence of closed nonpositively curved graph manifolds
\(M_k\), each an integral homology sphere with one JSJ torus, with
\(\tau(M_k)\to\infty\), such that the following quantities grow at
least exponentially in \(\tau(M_k)\):
\begin{enumerate}
\item the least degree of a finite fibered cover,
\item the least faithful unitary dimension and the least faithful
dimension in every prime characteristic, uniformly in the prime,
\item the least faithful dimension over each fixed finitely generated
field of characteristic zero.
\end{enumerate}
All of them are finite, while \(m_{\R}(\pi_1M_k)\le686\).
\end{corollary}

\begin{proof}
Consider the unimodular matrices
\[
 H_0=\mat{2}{1}{1}{1},\qquad
 H_{k+1}=H_k\mat{1}{1}{0}{1}H_k^{-1}\mat{0}{-1}{1}{0}.
\]
If the first column of \(H_k\) is \((a,b)^t\), then
\[
               H_{k+1}=\mat{a^2}{ab-1}{ab+1}{b^2}.
\]
Thus \(a=2^{2^k}\) and \(a/2\le b<a\) (the latter inequality also
follows from \(ab+1<a^2\)). For \(k\ge1\) put \(M_k=M(a,b)\).
The word length of \(H_k\) in a fixed finite generating set is
\(O(2^k)=O(\log a)\), by the recursion.

Write the second column as \((c,d)^t\). The two filling slopes in
the construction of \(X(a,b)\) are columns of \(H_k^t\), up to a
sign change of a coordinate. Thus the boundary maps taking a meridian
to these slopes can be written with \(O(\log a)\) letters as well,
allowing a fixed interchange or reflection. Fix triangulations
of the product piece and solid tori, and a common marked triangulation
of the model torus. Each of the finitely many generator maps can be
implemented by a triangulated torus cylinder with the two prescribed
boundary markings, using a common subdivision between the ends.
Concatenate these cylinders, with fixed collars for the initial
markings. The last gluing \eqref{splice} has a fixed matrix in the
\((\mu_i,f_i)\) bases. The construction uses \(O(\log a)\) tetrahedra,
also after a bounded number of subdivisions to obtain a simplicial
triangulation.

The first two assertions follow from \(D(ab)>3ab\). For the last,
let \(K_0\) be the algebraic closure of \(\Q\) in \(K\). This is a
number field, since \(K\) is finite over a purely transcendental
extension of \(\Q\). By \cref{arith}, using that \(a\) is a power of two,
every faithful dimension is at least
\[
       \min\{D(ab),[K(\zeta_a):K]\}
                         \ \ge\ \frac{a}{2[K_0:\Q]} .
\]
Indeed the cyclotomic extension is Galois and
\([K(\zeta_a):K]=[\Q(\zeta_a):K\cap\Q(\zeta_a)]\).
Finiteness follows from the integral representations above.
Finally only finitely many manifolds have bounded \(\tau\), whereas
the finite minimum fibered degrees tend to infinity. Hence
\(\tau(M_k)\to\infty\).
\end{proof}

\end{document}